\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=22mm,bottom=21mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{bracketleftbig}{005B}
  \pdfglyphtounicode{bracketrightbig}{005D}
  \pdfglyphtounicode{nequal}{2260}
\fi
\usepackage{xcolor}
\usepackage{enumitem,microtype,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{First-order recovery of successor closures}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={First-Order Recovery of Successor Closures on the Space of Finite Observations},
  pdfkeywords={Modal logic, definability, arithmetic, inner models}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}

\newcommand{\PP}{\mathcal P}

\newcommand{\RR}{\mathbb R}
\newcommand{\HH}{\mathcal H_{\mathrm{fin}}}
\newcommand{\A}{\mathfrak A}
\newcommand{\code}{\mathrm{c}}
\newcommand{\ha}{\mathbin{\|}}
\newcommand{\pair}[2]{\langle #1,#2\rangle}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\Eval}{Eval}
\DeclareMathOperator{\Seq}{Seq}
\DeclareMathOperator{\Adm}{Adm}
\DeclareMathOperator{\Conv}{Conv}
\DeclareMathOperator{\Bit}{bit}
\DeclareMathOperator{\Def}{Def}
\DeclareMathOperator{\tc}{tc}
\setlist{itemsep=2pt,topsep=4pt}

\allowdisplaybreaks[2]
\begin{document}
\title{First-Order Recovery of Successor Closures on the Space of Finite Observations}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
Starting from one vertex type, repeatedly assign to each vertex the
set of previous types of its successors. Suppose every coherent
sequence of types occurs at exactly one vertex. We recover the
closure of every successor set using one parameter-free
first-order formula in the edges, without any branching bound.
The proof tests convergence by seeking two distinct witnesses.
We show by a countable counterexample that separation of vertices
and fullness at every finite depth do not suffice. Up to parameter-free
bi-interpretation the graphs on the full space correspond to expansions
of full second-order arithmetic by a predicate on its set sort.
Countably branching graphs suffice. The least transitive inner models of ZF containing
the canonical carrier and the edges range over exactly the models
$L(\mathbb R,A)$ for $A\subseteq\mathbb R$. One optional edge per
designated vertex suffices to attain this range.
\end{abstract}


\section{Introduction}

Deleting an edge to a limit of other successors can leave every
finite observation unchanged. Can we recognize the missing limit
using only the remaining edges? In Example~\ref{ex:loop} one
self-loop distinguishes two graphs by a first-order sentence even
though their finite observations agree pointwise.

Consider the finite observations
\[
  \tau_0(x)=\varnothing,\qquad
  \tau_{h+1}(x)=\{\tau_h(y):xRy\}.
\]
They retain neither multiplicities nor labels. Let $Z$ be the space of
all coherent sequences of these observations, with its cylinder topology.
A relation $R$ on $Z$ is \emph{compatible} if $\tau_h(x)=x_h$ for
every $x\in Z$ and every $h$. Write $S_R(x)=\{y:xRy\}$. The closed
set $K(x)=\overline{S_R(x)}$ is independent of the compatible relation.
Section~\ref{sec:space} gives the construction and a criterion for
an abstract graph to have this presentation.

\paragraph{Main result.}
There is one first-order formula $\kappa(x,y)$ in a single binary
relation such that, simultaneously for all compatible $R$,
\[
          (Z,R)\models\kappa(x,y)\quad\Longleftrightarrow\quad y\in K(x).
\]
We also define convergence of coded sequences
(Theorem~\ref{t:recover}). We call a vertex's successor set its row.
Finite rows give ordered pairs. We code a sequence by taking
the closed representative of its indexed pairs. Those pairs are
isolated in the closed set and survive every dense selection. For a wrong candidate limit,
suitable bounds force all admissible rows to have the same closure.
Since only one vertex represents that closure, two distinct witnesses
cannot exist. Proposition~\ref{p:missing} shows how recovery can fail
on a dense proper subspace. The counterexample still has all finite
levels full and separates every pair of vertices at finite depth.
Even the use of finitely many parameters does not restore definability
in that example.

\paragraph{How much can the actual edges encode?}
Write $\mathbb R=\mathcal P(\omega)$ and put
$\mathfrak A=(\omega,\mathbb R,+,\cdot,\in)$. We use first-order
interpretations of structures with several sorts. The set sort here
is full. We prove both of the following assertions.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every compatible graph is uniformly bi-interpretable without
parameters with $(\mathfrak A,B_R)$, where $B_R\subseteq\mathbb R$
codes its edges (Theorem~\ref{t:bi}).
\item For every $A\subseteq\mathbb R$ there is a countably branching
compatible graph $(Z,R_A)$ uniformly bi-interpretable without parameters
with $(\mathfrak A,A)$ (Theorem~\ref{t:optional}).
\end{enumerate}
These statements concern the specified structures. They make no
categoricity assertion about first-order theories. In (ii) only one
edge at each of a fixed set of vertices is allowed to vary. Even the
cardinality of each successor set is fixed. With the same family we
determine the least inner models generated by the whole canonical
carrier and the actual edges (Theorem~\ref{t:spectrum}). In a Cohen extension two of these models disagree
on choice (Corollary~\ref{c:choice}). We work throughout in ZFC.

\paragraph{Relation to earlier work.}
The compact space with closed membership is classical. Forti and
Honsell \cite{FH} developed the hyperuniverse construction.
Abramsky \cite[Sections~5--6]{Abr} describes the metric completion of
the hereditarily finite sets and its Vietoris coalgebra. The limit of
the finite ordinals and the connection with second-order arithmetic
already appear in the account of positive set theory in
\cite[Section~7.2]{Holmes}. Esser
\cite[Theorem~11.1$'$]{Esser} proves mutual interpretability of
$\mathrm{GPK}^{+}$ and second-order arithmetic. Our result concerns
specified structures, with definable isomorphisms for both composite
interpretations and a common translation for all compatible graphs.

Kurz and Pattinson \cite[Corollary~4.5 and Section~4.2]{KP}
describe choices of coalgebra structure on a limit of finite
observations by sections of the next projection. In our case that
projection sends a set of successors to its sequence of finite
projections. Schr\"oder and Pattinson \cite[Section~2]{SP} discuss
nonuniqueness of coherent structures in quasi-canonical models.
The existence of countably branching realizations here already
follows from Levy \cite[Proposition~3.15 and Corollary~3.16]{Levy}
by taking $\kappa=\aleph_1$. We specify a predicate that can
be read back and prove the two composite isomorphisms definable,
while keeping all row cardinalities fixed.

The description of membership by matching at every depth has
particularly close antecedents. Forti and Honsell
\cite[Eq.~(1.4) and Lemma~1.1]{FH88} identify approximated membership
with membership in a closure. Forti and Hinnion
\cite[Sections~3 and~4.2]{FHi} give the sequence criterion and the
closed representative construction. Kozen and Ruozzi
\cite[Sections~6.3--6.4]{KR} construct canonical representatives using
a pseudometric on non-well-founded sets. In the language of final
chains, the graph of $K$ is $G_\omega$ in
\cite[Notation~3.12 and Lemma~3.15]{ALMMS}. The finite-depth test
for its edges is the case $i=\omega$ of \cite[Proposition~4.7]{Levy}.

The distinction here concerns the language and the input structure.
After a section is chosen, the only available symbol besides equality
is its actual edge relation. No projection, topology, or quantification
over other sections is given. We define the closed relation by one
first-order formula in that language, uniformly over the sections.

\section{Finite observations and the closed relation}\label{sec:space}
Let $T_0=\{\varnothing\}$ and $T_{h+1}=\PP(T_h)$. Let
$q_1:T_1\to T_0$ be constant and let $q_{h+2}:T_{h+2}\to T_{h+1}$
be direct image under $q_{h+1}$. In a graph $(X,R)$, possibly with loops, recall
\[
 \tau_0(x)=\varnothing,\qquad
 \tau_{h+1}(x)=\{\tau_h(y):xRy\}.
\]
Then $q_{h+1}\tau_{h+1}=\tau_h$. These types ignore labels and
multiplicities. In the membership graph on the hereditarily finite sets
$\HH=\bigcup_h T_h$, with arrows pointing to members,
each $t\in T_h$ realizes its own $h$-type. Each such finite set gives a
point of the inverse limit via its successive types. A coherent history is a sequence
$x_h\in T_h$ with $q_{h+1}(x_{h+1})=x_h$ for every $h$.
\subsection{The inverse limit}

Define the history space and its closed rows by
\[
 Z=\varprojlim_h (T_h,q_{h+1}),\qquad
 K(x)=\{y\in Z:y_h\in x_{h+1}\text{ for every }h\}.
\]
Coordinates start at zero. Give $Z$ the subspace topology from
the product of the finite discrete sets. The cylinders specified
by one coordinate form a countable clopen basis. Every cylinder
meeting $Z$ contains the history of a hereditarily finite set. Compactness follows from the finite product factors and
closed coherence equations. The construction of this completion
and its identification with its space of closed subsets is
classical \cite{Abr}. We recall the argument
to distinguish the information it fixes from the freedom left in
an actual relation.

For $W\subseteq Z$ write $\pi_h W=\{y_h:y\in W\}$.
One has $\pi_h K(x)=x_{h+1}$ since a prescribed member lifts
successively by coherence. In detail, $q_{h+1}[x_{h+2}]=x_{h+1}$, so each prescribed
member has a lift at the next level and its earlier coordinates
are fixed. For arbitrary $W\subseteq Z$ the cylinder base gives
\[
             y\in\overline W\quad\Longleftrightarrow\quad
             (\forall h)\;y_h\in\pi_hW.
\]
A closed $W$ is determined by all
its finite projections, as its complement is a union of cylinders.
Conversely $x_0=\varnothing$, $x_{h+1}=\pi_h W$ defines a
point $x$ with $K(x)=W$ for every closed $W$, including
$W=\varnothing$. In particular each possible closed set of
successors occurs exactly once. In fact $x\mapsto K(x)$ is a homeomorphism onto the Vietoris
hyperspace, including the empty set. Hitting a clopen cylinder and
missing it are coordinate tests. These tests generate the Vietoris
topology, since each closed row is compact and the cylinders form
a clopen basis. Conversely each coordinate of $x$ is specified by
finitely many such tests.

Call a relation on $Z$ compatible when its types satisfy
$\tau_h(x)=x_h$ at every $x$ and $h$. Thus every answer is
prescribed pointwise. We do not merely require the same set of
types to occur somewhere. Write $S(x)$ for its successors at $x$, also denoted $S_R(x)$.

\begin{lemma}\label{l:closed}
A relation is compatible if and only if
$\overline{S(x)}=K(x)$ for every $x$. The unique compatible relation
with closed rows is itself closed in $Z\times Z$. Any isomorphism
between compatible graphs on $Z$ fixes every point.
\end{lemma}
\begin{proof}
Compatibility gives $\pi_h S(x)=x_{h+1}$. Conversely these identities
give compatibility by induction. Taking the closure preserves all
finite projections and closed sets are determined by them. Finally the
conditions $y_h\in x_{h+1}$ are clopen, and their intersection is the
graph of the closed relation. An isomorphism preserves each type by
induction, hence fixes every coordinate.
\end{proof}

\subsection{A criterion on the original graph}
Allow any directed graph $G=(X,R)$, including $X=\varnothing$.
Write $M_h=M_h(G)=\{\tau_h(x):x\in X\}$. These finite sets
can be formed by successive partitions of the vertices.
For $h\ge0$ define
\[
 B_h=\PP(M_h)\setminus M_{h+1},\qquad
 F_h=\{i\in M_h:|q_{h+1}^{-1}(i)\cap M_{h+1}|=1\}.
\]
An element of $B_h$ is a proposed exact list of successor types
that occurs nowhere. Minimality means inclusion-minimality in
$B_h$, even though $B_h$ need not be upward closed.
A realized $h$-type \emph{splits} if it has at least two realized
lifts at the next level. Since every realized type has a lift,
$F_h$ consists exactly of the types that do not split.
Neither definition uses the names of the formal types $T_h$.
At depth $h$, every minimal forbidden list contains a split
type precisely when $\PP(F_h)\subseteq M_{h+1}$. Indeed a missing
subset of $F_h$ would contain a minimal missing subset. This includes
the empty list.

\begin{lemma}\label{l:types}
Assume that at an unbounded set of depths $h$ each inclusion-minimal
forbidden list has an entry that splits at the next depth. Then
$M_j=T_j$ for every $j$. Conversely, full finite levels leave no
forbidden lists.
\end{lemma}
\begin{proof}
A point has a \emph{bounded} type if the lengths of its forward
walks are bounded. Its label is defined recursively as the set of
labels of its successors, beginning with $\varnothing$ at a terminal
point. These sets are finite even with infinite branching, since
each preceding level has only finitely many possible labels.
For $t$ of rank strictly less than $j$,
\[
 \tau_j(x)=t \quad\Longleftrightarrow\quad
 x\text{ is bounded with label }t .
\]
Indeed the assertion for $t=\varnothing$ and $j\ge1$ tests absence
of successors. For nonempty $t$ apply induction to all successor
types in $t$ at depth $j-1$. Thus a realized such type never
splits again.

The strict rank bound is essential here. At depth one a loop
and a vertex leading only to a terminal vertex have the same type.

Fix a depth $h$ passing the test. Suppose a bounded label of rank at most $h$ is absent. Choose
such a $t$ of least rank. Each $s\in t$ occurs, and has rank
strictly less than $h$. Hence it gives an $h$-type
that can never split. The list of these types is forbidden,
since realizing it would realize $t$ at depth $h+1$, where
the label is exact. A minimal forbidden sublist contradicts
the condition, including when the sublist is empty.
Thus all bounded labels through rank $h$ occur. Their types at
depth $h$ equal the labels themselves, by induction even at
rank $h$. This gives $M_h=T_h$. Projection from these unboundedly many full levels
gives fullness at each earlier level, since every $q_i$ is onto.
\end{proof}
Use the fibres of $\tau_h$ to partition the original graph. Consider
the following three conditions. The last one quantifies over external
chains of cells and is used as a semantic hypothesis.
\begin{enumerate}[label=\textup{(\roman*)}]
\item At unboundedly many depths, every minimal forbidden list
has an entry that splits at the next depth.
\item Distinct vertices differ at some finite depth.
\item Every nested chain of nonempty cells, one from each
successive partition, has a common vertex.
\end{enumerate}

\begin{proposition}[The full history space]
\label{p:full}
A graph satisfies \textup{(i)--(iii)} exactly when its map to
finite histories identifies it with one of the compatible
graphs on all of $Z$. Each of \textup{(i)--(iii)} is necessary for the stated
identification with one representative per coherent history.
\end{proposition}
\begin{proof}
By Lemma~\ref{l:types} all finite levels are full.
Each coherent history prescribes nested nonempty cells. The
last two conditions give exactly one point with that history.
At each vertex the successors project onto its recorded lists,
giving compatibility by Lemma~\ref{l:closed}. The converse
follows from the projections of $Z$. For independence use, respectively, a single terminal point,
two disjoint copies of the closed system, and the membership
graph on $\HH$. Each satisfies the other two requirements. For the last example
the nested cells containing all sufficiently large finite ordinals
have empty intersection in the finite hierarchy.
\end{proof}

We identify $\HH$ with its image in $Z$. These points are isolated
by the strict rank test above, and dense because each type occurs
there. They are therefore exactly the isolated points of $Z$.
In particular
\begin{equation}\label{e:finite}
 x\in\HH\quad\Longleftrightarrow\quad
          (\exists h)\ \rk(x_h)<h .
\end{equation}
For the implication from right to left, the cylinder at that
coordinate can contain only the point with the prescribed bounded
label. Indeed that label determines all later types by recursion.

\subsection{The modal description}\label{s:modal}
For the connection between finite approximations and modal theories
see \cite[Section~5]{ALMMS}. Here $Z$ is the limit at stage $\omega$.
We make no identification of $Z$ with the final coalgebra of the
finite powerset functor. Take the variable-free modal language with Boolean
constants and the usual successor modalities. Put
$\chi_{0,\varnothing}=\top$ and set
\[
 \chi_{h+1,t}=
   \Box\left(\bigvee_{s\in t}\chi_{h,s}\right)
       \land \bigwedge_{s\in t}\Diamond\chi_{h,s}.
\]
The empty disjunction is false. By induction $\chi_{h,t}$ defines
the cylinder $x_h=t$ in every compatible graph. Conversely each
formula of depth $h$ has truth determined by the $h$-type, so its
truth set is clopen. Hence
\begin{equation}\label{e:modal}
 y\in K(x)\quad\Longleftrightarrow\quad
 \text{for every such $\varphi$, }\quad
       y\models\varphi\ \Longrightarrow\ x\models\Diamond\varphi .
\end{equation}
The right side is an external scheme. For the clopen algebra,
$R=R_*$ is the usual tightness condition on a general frame
\cite[Section~3]{KKV}, where $xR_*y$ means $y\in K(x)$.
We seek a single graph formula for the right side even when
tightness fails.

\section{Recovering the closed relation from the edges}\label{s:recover}

Fix an arbitrary compatible $R$. Our formulas use equality and $R$
only. Throughout the proofs write $S(x)=S_R(x)$, $u\in_R x$ for
$xRu$, and $u\in_*x$ for $u\in K(x)$. The topology and closed
membership are available in the proofs but are not symbols in the
formulas. The closed graph itself, oriented from sets to members,
will be denoted by $R_*$.

\subsection{Numbers, traces and sequences}

A finite subset of $Z$ has a unique representative as an actual row.
Indeed its closed representative exists by Section~\ref{sec:space},
and a dense subset of a finite closed set is the whole set. Two
equal actual rows have equal closures and hence the same vertex.
We use braces for these finite representatives. In particular
$\pair{u}{v}=\{\{u\},\{u,v\}\}$ is uniformly definable. This is
an injective pairing even in the presence of loops. The intersection
of the members recovers $\{u\}$ and their union recovers $\{u,v\}$.
It is also continuous, since
\[
  \pi_{h+2}(\pair{u}{v})=\{\{u_h\},\{u_h,v_h\}\}.
\]
Here $\pi_h$ also denotes the projection of a single point.
Compactness makes the pairing a homeomorphism onto its closed image.
For the corresponding closed-model argument see
\cite[Corollary~2.1 and its proof]{FHi} and
\cite[Lemmas~11.10--11.11]{Esser}.

\begin{lemma}\label{l:num}
The finite von Neumann ordinals $N=\{\bar n:n\in\omega\}\subset Z$
and their limit $\Omega$ are uniformly definable without parameters.
Their coordinates are $(\bar n)_h=\min(n,h)$ and $\Omega_h=h$, and
\[
             \overline N=K(\Omega)=N\cup\{\Omega\}.
\]
For the closed graph, the points with no infinite membership walk
are exactly $\HH$.
\end{lemma}
\begin{proof}
Use the following first-order test on $x$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The relation $\in_R$ strictly linearly orders $S(x)\cup\{x\}$
with greatest element $x$.
\item If $z\in_R x$, then $S(z)\subseteq S(x)$.
\item Either $S(x)$ is empty or it has a greatest member for this order.
\end{enumerate}
Within the order every row is precisely the full set of strict
predecessors. Points with finitely many predecessors form an initial
segment which is finite or has order type $\omega$. Successive finite
rows identify these points with the corresponding finite ordinals.
The coordinate formula for $\bar n$ follows by induction, as its row
consists of all smaller ordinals.

If the initial segment is finite, every point of the remaining tail
has a predecessor in the tail. Otherwise that point itself would have
only finitely many predecessors. All tail points now have the same
$h$-type for every $h$, by induction, since they see the same initial
segment and the one common tail type. This leaves at most one tail
point, contradicting the predecessor requirement unless the tail is empty.

If the initial segment has type $\omega$, every tail point has $h$-type
$h$. Indeed the finite predecessors supply exactly the types $0,\ldots,h$
at depth $h$, and by induction any further predecessors add no type.
Separation leaves at most one tail point. Since the order has a greatest
element it must then be $x$, contradicting (c). The test therefore
defines exactly $N$.

The coordinates give the stated limit and its closed row. The point
$\Omega$ is the unique $z$ with $N\subseteq S(z)\subseteq N\cup\{z\}$.
For existence, each finite ordinal is isolated in $K(\Omega)$,
so it must belong to $S(\Omega)$. For uniqueness
the same induction on types gives $z_h=h$. In particular the self-loop
at $\Omega$ need not be present.

Finally, in the closed graph the conditions for an infinite walk
starting at a given point are closed conditions in $Z^\omega$.
Walks of arbitrarily large finite length make them finitely satisfiable.
Compactness gives an infinite walk. Bounded walks characterize $\HH$
by the bounded labels of Lemma~\ref{l:types}. Walks here may repeat vertices.
\end{proof}

In particular $N$ is not a closed row. The extra limit and the
well-founded part in the closed case are familiar features of
hyperuniverses \cite[Theorem~2(i)]{FHchoice}. See also
\cite[Proposition~4.11]{Levy} for the successors at the ordinal limit.
The order test above works with nonclosed rows as well.

\begin{lemma}\label{l:seq}
In every compatible graph one can uniformly interpret $\A$ and code
all sequences of vertices, with a definable evaluation relation.
\end{lemma}
\begin{proof}
Addition and multiplication on $N$ are given by bijections of
finite tagged unions and finite products with finite ordinals.
The tags may be $\bar0,\bar1$. All finite graphs of functions have
representatives using the pairing above. Totality, functionality and
bijectivity are first-order conditions on these graphs.

Encoding by traces on isolated points has a precedent in
\cite[Proposition~6.5 and Theorem~6.6]{Esser}. For ordinal codes
compare \cite[Definition~6.10 and Lemma~6.11]{Levy}. We need to
read every bit independently of the selection of dense rows.
For $a\in\RR$ put
\begin{equation}\label{e:trace}
 E_a=\{2i:i<\omega\}\cup\{2i+1:i\in a\},\quad
 D_a=\{\bar n:n\in E_a\},\quad K(x_a)=D_a\cup\{\Omega\}.
\end{equation}
The even positions force $\Omega$ into the closure of $D_a$.
The displayed closed row thus has a unique representative $x_a$,
and $D_a\subseteq S(x_a)\subseteq D_a\cup\{\Omega\}$.
The formula $Q(z)$ saying that $S(z)$ contains all even ordinals and
is contained in $N\cup\{\Omega\}$ defines exactly the family of the
$x_a$. Read $i\in a$ as $\overline{2i+1}\in_R x_a$. The two sorts of
this interpretation are $N$ and $Q$, and every external subset of
$\omega$ is represented. No choice about the edge to $\Omega$ affects
an incidence bit.

For sequences use the formulas
\[
 \Eval(c,i,z)\ \longleftrightarrow\ i\in N\ \land\ \pair{i}{z}\in_R c,
 \qquad
 \Seq(c)\ \longleftrightarrow\
       (\forall i\in N)(\exists! z)\,\Eval(c,i,z).
\]
Given arbitrary $z_i\in Z$ for $i<\omega$, choose $c$ with closed row
the closure of $\{\pair{\bar i}{z_i}:i<\omega\}$. In the closed
image of the pairing all new limits must have first coordinate
$\Omega$. Each prescribed pair is isolated in that closure, by its
first coordinate. Thus the actual row contains every required pair
and has no competing value at a finite index. A sequence may have
more than one code. Its values are unique for each valid code.
\end{proof}

\subsection{Two witnesses for convergence}

To see the obstacle, fix a sequence $(z_i)$ and a proposed limit $x$.
In the closed graph, convergence is equivalent to the existence of
a vertex whose row is exactly
\[
          \{\pair{\bar i}{z_i}: i<\omega\}\cup\{\pair{\Omega}{x}\}.
\]
This is the closed graph test for a function on $N\cup\{\Omega\}$
with compact domain and compact Hausdorff target, as in
\cite[Theorem~2(iii)]{FHchoice}. It fails for actual rows.
For example, take $z_i=z\ne x$ for all $i$. The displayed set
is missing just $\pair{\Omega}{z}$ from its closure. We can choose
it as the actual row of the representative of that closure and
leave all other rows closed. The exact row test now accepts a
wrong limit. The next test avoids this dependence on the selection.

\Needspace{10\baselineskip}
\begin{theorem}[Uniform recovery]\label{t:recover}
There are parameter-free first-order formulas $\Conv(c,x)$ and
$\kappa(x,y)$ in the language of a directed graph such that for
every compatible $R$, the first holds exactly for valid codes
of sequences converging to $x$ and the second holds exactly for
$y\in K(x)$.
\end{theorem}
\begin{proof}
For $\Seq(c)$ with values $z_i$, introduce the following abbreviations.
\[
 D=\{\pair{\bar i}{z_i},\pair{\bar i}{x}:i<\omega\},
 \qquad p=\pair{\Omega}{x},\qquad v_y=\pair{\Omega}{y}.
\]
Membership in $D$ is the formula
\[
  (\exists i\in N)(\exists z)\,
  [\Eval(c,i,z)\land(t=\pair{i}{z}\lor t=\pair{i}{x})]
\]
on $t$. In particular no point for $D$ is required. Let
$\Adm(c,x,y,w)$ abbreviate
$D\subseteq S(w)\subseteq D\cup\{p,v_y\}$, with both inclusions
tested on all vertices. Define
\begin{align}
\Conv(c,x)\ \longleftrightarrow\ &\Seq(c)\ \land\
 \forall y\ne x\ \exists w\,\exists w'\,
 \bigl[w\ne w'\ \land\ \Adm(c,x,y,w) \notag\\[-2pt]
 &\hspace{41mm}{}\land\ \Adm(c,x,y,w')\bigr].\label{e:conv}
\end{align}
The closure of $D$ consists of $D$, $p$ and the points $v_y$ for
subsequential limits $y$ of $(z_i)$. Indeed we can pull convergent
sequences back through the pairing. At a fixed finite index there
are at most two values, and a sequence of distinct indices can
accumulate only at $\Omega$ in its first coordinate. Each point of
$D$ remains relatively isolated after adjoining $p,v_y$.

If $z_i\to x$, then $D\cup\{p\}$ and $D\cup\{p,v_y\}$ are distinct
closed sets whenever $y\ne x$. Their representatives both satisfy
the bounds, as the actual rows must contain all isolated points.
Conversely, if convergence fails, compact metrizability gives a
subsequential limit $y\ne x$. For this $y$ every admissible $w$ satisfies
\[
     D\subseteq S(w)\subseteq D\cup\{p,v_y\}\subseteq\overline D .
\]
Consequently $K(w)=\overline D$, and at most one such $w$ exists.
This proves \eqref{e:conv} in both directions.

Finally put
\[
 \kappa(x,y)\ \longleftrightarrow\
 \exists c\,\bigl[\Conv(c,y)\land
   \forall i\,\forall z\,(\Eval(c,i,z)\longrightarrow xRz)\bigr].
\]
A point lies in the closure of $S(x)$ exactly when some sequence
from that row converges to it. The empty row admits no such code.
\end{proof}

\begin{corollary}\label{c:sat}
Within the class of compatible graphs, modal saturation in the
variable-free language is expressed by the single first-order sentence
$\forall x\,\forall y\,(xRy\leftrightarrow\kappa(x,y))$.
\end{corollary}
\begin{proof}
The equivalence of modal saturation and image compactness is
known \cite[Proposition~7.2 in the preprint]{dGP}. Here the
modal topology is the cylinder topology by Section~\ref{s:modal}.
For completeness, saturation means that a family of modal formulas finitely
satisfiable among the successors of a vertex is jointly satisfiable
there. A closed row has this property by compactness and clopenness
of the truth sets. If $y\in K(x)\setminus S(x)$, then the formulas
$\chi_{h,y_h}$ of Section~\ref{s:modal} are finitely satisfiable in
$S(x)$ but their only possible joint realization is $y$.
\end{proof}

The full carrier matters in both directions of the test. Existence
of representatives supplies the two witnesses when the sequence
converges. Uniqueness rules out a second witness when it does not.

\subsection{When some histories are missing}

For a graph $G$ put
\[
 C_G(x,y)\quad\Longleftrightarrow\quad
          (\forall h)\ \tau_h(y)\in\tau_{h+1}(x).
\]
Each finite observation of $y$ must occur among the successors of
$x$. If histories separate points, $C_G$ gives row closure in the
subspace of realized histories. The next result shows that fullness
of all finite levels cannot replace realization of all coherent
histories in Theorem~\ref{t:recover}.

\Needspace{10\baselineskip}
\begin{proposition}\label{p:missing}
There is a countable graph with every finite level full and all
histories pairwise distinct in which $C_G$ is not first-order
definable, even with finitely many parameters.
\end{proposition}
\begin{proof}
We adapt the familiar example of finite paths of unbounded length
\cite[Example~2.23]{BRV}. The markers below separate all histories
without distinguishing the roots in any fixed neighborhood once
$n$ is large.

Start with the membership graph on $\HH$ and a new vertex $s$
whose only successor is itself. For each $n\ge1$ add two roots
$r_{n,0},r_{n,1}$. Give each root one outgoing edge to the head of
each of countably many disjoint directed paths indexed by $k<\omega$.
The number of edges from the head to the last vertex is
\[
               d(n,0,k)=n+k,\qquad d(n,1,k)=n .
\]
The last vertex is a marker $t_m$, with a distinct positive integer
$m$ for each triple $(n,i,k)$. Its only successors are $s$ and
$\bar m$. All paths for different triples have disjoint vertex
sets. There are no further edges.

The original finite sets still realize all finite levels. All added
vertices have arbitrarily long walks, so none shares its history
with an original vertex. Among the added vertices a finite observation
singles out each $t_m$. Indeed it is the only added vertex with
successor $\bar m$, and $\tau_{m+1}$ isolates $\bar m$ by the strict
rank test. Each marker and each earlier vertex of its path has a
unique predecessor. Thus, working backwards, each vertex of that
path and its root can be singled out among the added vertices.
At each step take depth at least two. Every added vertex has
$2$-type $\{1\}$, since every marker index is positive, whereas
the only original vertices targeted by added ones are ordinals,
with $2$-types in $\{0,1,2\}$. Thus no such ordinal can interfere.
This separates $s$ from each other added point as well.
The distinguishing depth can depend on the point.

In particular $\tau_3(t_m)\ne\tau_3(s)$.
This difference propagates back along $n$ edges by taking singletons.
All heads at $r_{n,1}$ therefore differ from $s$ at depth $n+3$.
At $r_{n,0}$ the path lengths are unbounded, so for each $h$ a
head with at least $h$ steps before its marker has type $\tau_h(s)$.
Thus $C_G(r_{n,0},s)$ holds and $C_G(r_{n,1},s)$ fails.

Suppose that a formula defines $C_G$. Name $s$ and any finitely many
parameters by unary singleton predicates. Then $C_G(x,s)$ is defined
by a unary formula in this relational expansion. Bind the named
arguments existentially and require each to satisfy its singleton
predicate. Unary predicates create no new adjacencies.
By Gaifman locality
\cite{Gai}, within this fixed structure its truth depends only on
the isomorphism type of a rooted neighborhood of some fixed radius
$b$. Indeed the sentence components of a Gaifman normal form have
constant truth value here. Distance is measured in the underlying
undirected graph.

For $n>b$ both radius-$b$ neighborhoods consist of the root and
countably many outward paths truncated at distance $b$, with no
markers. Taking $n$ large enough also avoids the finitely many named
points. The rooted neighborhoods are isomorphic, contradicting
the two different answers.
\end{proof}

This example shows that conditions (i) and (ii) of
Proposition~\ref{p:full} together do not suffice. Particular
incomplete graphs can still admit a definition. On $\HH$ alone,
for example, each row is finite and $C_G$ is just the edge relation.
\section{A predicate on the sets of natural numbers}\label{s:bi}

Two structures are bi-interpretable here if each is first-order
interpretable in the other and each composite has a definable
isomorphism to the original structure. All formulas, including
those for the isomorphisms, are parameter-free. A predicate on
the second sort is a symbol for one set of reals. It does not
supply variables ranging over all sets of reals.

\subsection{A single formula for the whole history}

Use a fixed primitive recursive bijection $[\, ,\, ]:\omega^2\to\omega$,
distinct from the vertex pairing $\pair{\,}{\,}$. Use the Ackermann
code $b$ on $\HH$ and the real code $\code$ on $Z$ given by
\begin{equation}\label{e:hist}
 b(t)=\sum_{s\in t}2^{b(s)},\qquad
 j_h(x)=b(x_h),\qquad
 \code(x)=\{[h,j_h(x)]:h<\omega\}.
\end{equation}
Put $m_0=1$ and $m_{h+1}=2^{m_h}$. The codes of $T_h$ are precisely
the numbers below $m_h$. Direct image on finite sets computes the
truncation tables recursively. Hence the set of valid history codes
is arithmetically definable. For two such codes the closed incidence
$y\in_*x$ says that at each $h$ the bit of $j_{h+1}(x)$ at position
$j_h(y)$ is one, counting from zero.

\begin{lemma}\label{l:hist}
There is a single first-order formula $\theta(x,h,j)$ in $R$,
uniform for all compatible $R$, expressing $j=j_h(x)$ for $h,j$
in the interpreted number sort.
\end{lemma}
\begin{proof}
Use $u\in_* z$ as an abbreviation for $\kappa(z,u)$ by
Theorem~\ref{t:recover}. Quantify over one vertex coding a table of
vertices $C_{i,j}$ for $0\le i\le h$ and $j<m_i$. More explicitly,
the row of the table consists of the pairs
$\pair{[i,j]}{C_{i,j}}$, with the numeric index represented by its
finite ordinal. Require exactly one value for each index in range
and no other entries. All bounds are arithmetical and the table
itself is finite. Require $K(C_{0,0})=Z$ and, for every $i<h$,
$j<m_{i+1}$ and $z\in Z$, require
\begin{equation}\label{e:table}
 z\in_* C_{i+1,j}\quad\Longleftrightarrow\quad
 \forall k<m_i\
 \bigl((\exists u\in_* z\,\,u\in_* C_{i,k})
                \longleftrightarrow \Bit_k(j)=1\bigr).
\end{equation}
Inductively the prescribed closed row of $C_{i,j}$ is the clopen
cylinder $j_i(z)=j$, since $\pi_iK(z)=z_{i+1}$. Each such row has a
unique closed representative, so the whole finite table exists.
Its entries may have infinite rows. We test $j<m_h$ and
$x\in_* C_{h,j}$ in such a table. Quantifying over the table rather
than writing out one formula for each depth makes $\theta$ uniform.
\end{proof}

\subsection{Both directions of the interpretation}

For reals $a,b$ write $a\ha b=\{2i:i\in a\}\cup\{2i+1:i\in b\}$.
Given a compatible graph define its edge code
\[
       B_R=\{\code(x)\ha\code(y):xRy\}\subseteq\RR .
\]

\begin{theorem}\label{t:bi}
For every compatible $R$, the graph $(Z,R)$ and the expansion
$(\A,B_R)$ are uniformly bi-interpretable. For the closed graph
$(Z,R_*)$ the extra predicate may be omitted.
\end{theorem}
\begin{proof}
In arithmetic take the valid history codes and use $B_R$ on
interleavings to read an edge. For the closed graph the bit test
after \eqref{e:hist} already defines its edges.

Conversely interpret $\A$ by Lemma~\ref{l:seq}. For a vertex $x$
the unique representative $u$ of $\code(x)$ in this interpretation
is defined by the formula
\begin{equation}\label{e:graphcomp}
 \Gamma(x,u)\quad\longleftrightarrow\quad
 Q(u)\land
 \forall h,j\in N\
   \bigl(2[h,j]+1\in_R u\ \longleftrightarrow\ \theta(x,h,j)\bigr).
\end{equation}
Here and below numerical expressions in a graph formula denote
the corresponding finite ordinals. The pairing on numbers is onto,
so every odd position is specified. Lemma~\ref{l:hist} and fullness
of the set sort show that $\Gamma$ defines $x\mapsto x_{\code(x)}$.
Declare a represented real to satisfy the extra predicate exactly
when it interleaves the two represented codes of some edge.
This defines $B_R$ and makes $\Gamma$ the required isomorphism
from the graph to the composite interpretation.

For the composite starting in arithmetic, send $n$ to
$\code(\bar n)$ and $a$ to $\code(x_a)$. These assignments are
arithmetical. In fact $j_h(\bar n)=b(\min(n,h))$,
$j_0(x_a)=0$ and
\begin{equation}\label{e:arithcomp}
 j_{h+1}(x_a)=2^{b(h)}
          +\sum_{\substack{i\in E_a\\i<h}} 2^{b(i)} .
\end{equation}
The first summand records $h$, the common $h$-coordinate of
$\Omega$ and all $\bar i$ with $i\ge h$.
Finite rows identify the numbers, and the tagged-union and product
tests preserve their arithmetic. Reading the odd ordinals in
$S(x_a)$ gives exactly $a$. By
\eqref{e:graphcomp} it also reconstructs the predicate $B_R$ on
those sets. This proves definability and preservation for the
second composite. All translations are effective and uniform.
\end{proof}

\Needspace{10\baselineskip}
\begin{theorem}[One optional edge per designated row]\label{t:optional}
For each $A\subseteq\RR$ there is a compatible $R_A$ with countable
rows such that $(Z,R_A)$ and $(\A,A)$ are uniformly bi-interpretable.
As $A$ varies, all changes are confined to the edges $(x_a,\Omega)$,
and each row keeps its cardinality.
\end{theorem}
\begin{proof}
Use the vertices of \eqref{e:trace}. Put
\begin{equation}\label{e:optional}
 S_{R_A}(x_a)=
 \begin{cases}
   D_a\cup\{\Omega\},& a\in A,\\
   D_a,&a\notin A.
 \end{cases}
\end{equation}
These rows are countably infinite and have the same prescribed
closures in both cases. For each other $x$ choose one point of
$K(x)$ in every cylinder meeting it, using the lexicographically
least continuation in the numerical coordinate codes. Take the
set of these choices as the row, including the empty row when
$K(x)=\varnothing$. The result is countable and dense in $K(x)$.
Compatibility follows from Lemma~\ref{l:closed}.

We give the definability detail for the choices. A prefix of
length $h+1$ with last value $y_h$ extends into $K(x)$ precisely
when it is coherent and $y_h\in x_{h+1}$. Thus a chosen branch
is a member of $K(x)$ that, from some level on, always takes
the least coded lift in the next projection. This test is
arithmetical on the two histories. Whether $x=x_a$ for some $a$
and the recovery of that $a$ can also be checked arithmetically.
Given a history $x$, form the candidate $a_x$ by
\begin{equation}\label{e:inverse}
     k\in a_x \quad\Longleftrightarrow\quad
     \Bit_{b(2k+1)}\bigl(j_{2k+3}(x)\bigr)=1 .
\end{equation}
In \eqref{e:arithcomp} take $h=2k+2$. The index $2k+1$ is strictly
below $h$, so its bit is separate from the compulsory bit at $b(h)$.
For instance $b(3)=11$, so $1\in a_x$ tests bit $11$ of $j_5(x)$.
Now $x$ is designated exactly when \eqref{e:arithcomp} holds at
every height with $a=a_x$. This is an arithmetic test, by substituting
\eqref{e:inverse} for membership in $a_x$. Hence $(\A,A)$ defines $B_{R_A}$.

Conversely $(\A,B_{R_A})$ defines $A$ by testing whether
$\code(x_a)\ha\code(\Omega)$ belongs to $B_{R_A}$.
These are definitions on the same two sorts with inverse
translations on the indicated structures. Apply Theorem~\ref{t:bi}.
In the graph the predicate on the interpreted set sort is simply
$\Omega\in_R x_a$.
\end{proof}

\begin{example}\label{ex:loop}
Take $A=\varnothing$ and $A'=\{\omega\}$, where $\omega$ is the real
consisting of all natural numbers. Then $x_\omega=\Omega$.
The two graphs differ only at the loop $(\Omega,\Omega)$.
All their finite observations agree pointwise. Yet the sentence
asserting a loop at the vertex defined as $\Omega$ in
Lemma~\ref{l:num} distinguishes them.
\end{example}

\begin{corollary}\label{c:order}
For the family in Theorem~\ref{t:optional}, $R_A$ is definable
without parameters on $(Z,R_B)$ if and only if $A$ is definable
without parameters in $(\A,B)$.
\end{corollary}
\begin{proof}
The vertices $x_a$ and $\Omega$ have the same meanings in every
graph of the family. If $R_A$ is definable, read $A$ from the edges
in \eqref{e:optional} and use the definable composite in arithmetic.
In the other direction use a definition of $A$ in the arithmetic
interpreted in $(Z,R_B)$, and change the answer given by $R_B$
only for pairs $(x_a,\Omega)$, using this definition on $x_a$.
\end{proof}

\paragraph{An independent check for countable rows.}
For a countably branching compatible graph there is a direct route
to Lemma~\ref{l:hist} that does not use Theorem~\ref{t:recover}.
For a given $x$, use Lemma~\ref{l:seq} to quantify over a sequence
$(v_i)$ with $v_0=x$ whose range is closed under taking actual
successors. Such a sequence exists by enumerating the vertices
reachable from $x$, allowing repetitions. Use the interpreted set
sort to code a total function $f:\omega^2\to\omega$. Require
$f(i,0)=0$ and, for all $i,h,k$,
\[
 \Bit_k(f(i,h+1))=1 \quad\Longleftrightarrow\quad
    \exists j\, (v_i R v_j \land f(j,h)=k).
\]
The actual type codes give a solution. Induction on $h$ forces
$f(i,h)=j_h(v_i)$ for every solution, so $f(0,h)$ suffices.
For uncountable rows the required enumeration can fail. This is
where the unrestricted recovery argument is useful.

\clearpage
\section{Inner models on a fixed carrier}\label{s:model}

We now use the actual graph as a set of ordered pairs of histories
in the ambient universe. An arbitrary relabelling could introduce
additional parameters. We therefore always use the canonical
$Z$ of Section~\ref{sec:space} with every external coherent history.
The countable system of finite tables alone is constructible and
need not determine the full set of ambient reals inside an inner model.

\subsection{The parameters in the construction}

For $A\subseteq\RR$ let $L(\RR,A)$ mean $L(\pair{\RR}{A})$,
with the ordered pair as a set in the model. Concretely put
\[
 U_0=\tc(\{\pair{\RR}{A}\}),\qquad
 U_{\xi+1}=\Def(U_\xi,\in),\qquad
 U_\lambda=\bigcup_{\xi<\lambda}U_\xi
       \quad(\lambda\text{ a nonzero limit}).
\]
The ordered pair here is formed in the ambient universe.
The operator $\tc$ gives the least transitive superset, and definitions use
finitely many parameters from the current level. This construction
differs from using $A$ merely as a predicate in $L[A]$.
By relative constructibility \cite[Definition~7.34 and Lemma~7.35]{Lietz},
the union through all ordinals is the least transitive inner model
of ZF containing $\RR$ and $A$ as elements. All inner models under
discussion contain all ordinals. Class assertions are understood
one formula at a time.

The construction uses ordinary first-order definability. Even a
single operation on formulas suffices in addition to atomic tests,
parameters and substitutions. From $P,Q$ form
$\neg\exists z\,(P(\bar x,z)\lor Q(\bar x,z))$.
A dummy $z$ gives NOR on a nonempty domain, and taking $P=Q$
and negating gives existential projection.

\begin{lemma}\label{l:construct}
In ambient ZFC, $W=L(\RR,A)$ satisfies dependent choice. It satisfies
choice if and only if it has a well-order of $\RR$. Moreover
\[
           H_{\omega_1}^W=H_{\omega_1}^V,\qquad
           \omega_1^W=\omega_1^V.
\]
If the two starting sets are held fixed, each level is absolute
between a ground universe and a set-forcing extension.
\end{lemma}
\begin{proof}
We recall the coding argument because the real parameter used in
the forcing application matters. Each element of $U_\xi$ has
a finite tree of definitions. A leaf names a real or one of
the finitely many additional base objects, or specifies a definition
with no parameters over a recorded earlier stage. At each other node
record an earlier level, a formula and the trees for its parameters.
This follows by induction, using a finite list of parameters at
each successor step. All real labels in the tree can be packed into
one real. For fixed $\xi$ the remaining data can be well-ordered by
finite shape and ordinal labels. Evaluation uses satisfaction for
set structures and is definable uniformly in the base and $\xi$.
Thus in $W$ there is a uniformly specified surjection
\[
                     d_\xi:\gamma_\xi\times\RR\longrightarrow U_\xi
\]
for some ordinal $\gamma_\xi$, assigning a default value to invalid
codes. A well-order of $\RR$ in $W$ now well-orders each level by
least names, proving the choice criterion.

Let $X,E,x_0\in W$, where $x_0\in X$ and $E$ is a serial relation
on $X$. Take $X\subseteq U_\xi$. At a point $x$ use the least
$\eta<\gamma_\xi$ for which some $r\in\RR$ gives an $E$-successor
$d_\xi(\eta,r)$ of $x$. In the ambient universe choose such a real
at each successive step. The whole sequence of reals is coded by
one real, hence belongs to $W$. Given that sequence, recursion
inside $W$ reconstructs the same path, since the least-index test
is absolute for the specified sets. This proves dependent choice.

Every hereditarily countable set in $V$ has a real code for a
pointed well-founded extensional relation on a subset of $\omega$.
Its collapse in $W$ agrees with its actual collapse. Conversely a
countable enumeration in $W$ remains one in $V$. Applying this to
countable ordinals gives the assertion about $\omega_1$.
Finally, satisfaction over a fixed set structure is absolute.
Induction gives the same levels for the fixed base. When forcing
adds reals, rebuilding the space using all new histories changes
the base and is outside this last assertion. If no reals are added,
the entire history space is unchanged.
\end{proof}

\subsection{The range of least inner models}

Let $\mathcal U(R)$ denote the least transitive inner model of ZF
containing both $Z$ and the compatible relation $R$. Its existence
also follows from the next proof.

\begin{theorem}\label{t:spectrum}
The least inner model containing $Z$ and its closed relation is
$L(\RR)$. For every compatible $R$ and every $A\subseteq\RR$,
\[
             \mathcal U(R)=L(\RR,B_R),\qquad
             \mathcal U(R_A)=L(\RR,A).
\]
In particular the family of Theorem~\ref{t:optional} realizes the
entire range. Every individual row of every $R_A$ belongs to
$L(\RR)$.
\end{theorem}
\begin{proof}
From $\RR$ recover $Z$ by the arithmetical test for history codes
and recover $K$ by its coordinate definition. Conversely, in any
transitive inner model containing $Z$, form for each $z\in Z$ the
set $\{i<\omega:\overline{2i+1}\in K(z)\}$. At $x_a$ this set is
$a$, so Replacement on $Z$ recovers exactly the ambient $\RR$.
This proves the first assertion. With these data available,
the edge relation and $B_R$ are recoverable from one another by
\eqref{e:hist}. This gives the first equality by minimality.

The construction of $R_A$ uses only $\RR$ and $A$, including the
least-lift rule for ordinary rows. From the resulting graph recover
\[
                   A=\{a\in\RR:x_a R_A\Omega\}.
\]
This proves the second equality. Each vertex is hereditarily
countable, as is each countable row in the ambient universe.
Apply Lemma~\ref{l:construct} with empty parameter. What can
require $A$ is the assignment of all rows to vertices at once.
\end{proof}

For instance $\mathcal U(R_A)\subseteq\mathcal U(R_B)$ holds
exactly when $A\in L(\RR,B)$. Thus complementary sets of optional
edges yield the same inner model. This comparison concerns relative
constructibility. Corollary~\ref{c:order} concerns first-order
definability on a fixed structure.

\begin{corollary}\label{c:choice}
In an extension of $L$ by $\operatorname{Add}(\omega,\omega_1^L)$
there are two countably branching compatible graphs on the same
$Z$ with the same row cardinalities at every vertex. One generates
an inner model satisfying $\mathrm{ZF}+\mathrm{DC}+\neg\mathrm{AC}$
and the other generates the entire extension, which satisfies ZFC.
In particular this assertion is consistent relative to ZFC.
\end{corollary}
\begin{proof}
The failure of choice in $L(\RR)$ after adding $\aleph_1$ Cohen
reals is standard. See \cite[proof of Theorem~31]{FHR} and
\cite[p.~6]{Chen}. We include the argument to specify the parameters
fixed by the automorphism, using \cite[Chapters~14--15]{Jech}. Let $G$ be
generic over $L$ for the finite partial functions on
$\omega_1^L\times\omega$ with values in $2$, and let $g_\alpha$
be the real in row $\alpha$ of $\bigcup G$. The forcing has the
countable chain condition by the delta-system lemma applied to
finite domains, thinning to a common assignment on the root.
Each real has a name supported on countably many coordinates,
using maximal antichains deciding the successive bits.

A well-order of all reals in $L(\RR)$ would be a true well-order
in $L[G]$ by its internal isomorphism to an ordinal. By the finite
tree argument in Lemma~\ref{l:construct}, it would be definable in
$L[G]$ from ordinal parameters and one real, since the full set
of reals is parameter-free definable. Choose a condition forcing
this definition to give a well-order, with a countably supported
name for the real parameter. Pick $\alpha$ off both supports.
Strengthen the condition to $q$ deciding the ordinal position of
$g_\alpha$. Flip a bit in row $\alpha$ outside the finite domain
of $q$. This automorphism fixes $q$, the parameter name and the
ordinal names. It follows that $q$ forces the changed real to occupy
the same position, even though the two reals differ at that bit.
This contradiction and Lemma~\ref{l:construct} give the conclusion
for $R_\varnothing$.

Choose in $L$ distinct reals $r_\alpha$ for $\alpha<\omega_1^L$.
In the extension put
\[
                A=\{r_\alpha\ha g_\alpha:\alpha<\omega_1^L\}.
\]
The class $L(\RR,A)$ contains $L$ and hence the entire chosen
sequence of tags. It recovers each $g_\alpha$ and their joint sequence.
It also recovers $G$ as the set of ground conditions contained in
$\bigcup G$, since directedness combines the finitely many required bits.
By recursion on ground names it contains every element of $L[G]$.
Theorem~\ref{t:spectrum} gives the conclusion for $R_A$. Both graphs
are constructed in this one extension, using its full space of histories.
\end{proof}

The example changes exactly $\aleph_1$ edges, one for each
distinct tag, since the forcing preserves $\omega_1$.
This is minimal in the extension. For any two compatible relations
$R,S$ on the canonical carrier with countable symmetric difference,
$R\mathbin{\triangle}S$ is hereditarily countable and belongs to
$L(\RR)$ by Lemma~\ref{l:construct}. Each generated model therefore
recovers both relations, so $\mathcal U(R)=\mathcal U(S)$.

These are externally generated models. Choice inside a hyperuniverse
\cite{FHchoice} is a different question.

\appendix
\section{What is represented by the different sorts}\label{s:app}

\subsection{Traces and countable sets}
For clarity we relate the interpretation to two familiar codings.

\begin{proposition}\label{p:traces}
In the closed graph, for each $a\in\RR$ there is a unique $t_a$ with
\[
          K(t_a)=\{\bar i:i\in a\}\cup\{\Omega\}.
\]
The map $a\mapsto t_a$ is a homeomorphism onto a closed subset $P$
of $Z$. The set $P$ itself occurs as a closed row.
\end{proposition}
\begin{proof}
The displayed set is closed, and all such vertices are characterized
by $\Omega\in_* t$ and $K(t)\subseteq N\cup\{\Omega\}$.
At height $h+1$ the coordinate of $t_a$ consists of
$\{i<h:i\in a\}\cup\{h\}$. This proves continuity, and the finite
ordinal members determine $a$. Use compactness of $2^\omega$ and
the bijection of Section~\ref{sec:space}.
\end{proof}

Compare the ordinal traces in \cite[Proposition~6(3)--(4)]{Fack}.
The two coding rules are related by $x_a=t_{E_a}$. In particular
$x_\omega=t_\omega=\Omega$. For finite $a$, the finite ordinals
indexed by $a$ do not accumulate at $\Omega$. In $D_a$ the even
ordinals make the edge to $\Omega$ optional for every $a$.

\begin{corollary}\label{c:hc}
Every compatible graph uniformly interprets the complete ordered
field of real numbers and $(H_{\omega_1},\in)$ without parameters.
\end{corollary}
\begin{proof}
Use Lemma~\ref{l:seq}. Rational numbers have arithmetic codes.
Represent a real number by a nonempty proper lower cut of the
rationals with no greatest element. Order is inclusion. For addition
take the rationals below a sum of members of the two cuts, and for
positive factors take the rationals below a product of positive
members. Negation sends a cut $C$ to the rationals below some
$-q$ with $q\notin C$. The remaining cases follow by signs and
zero. Every nonempty family bounded above has its union as a cut,
since the set sort contains every subset of the rationals.

For the second interpretation use the standard coding by countable
relations, related to the tree interpretation in
\cite[Section~5.1, Theorem~5.1.13]{Krapf}. Code a pointed relation
on a domain $D\subseteq\omega$, with $uEv$ pointing from a set
to a member. Require reachability from the root, extensionality, and
\[
       \forall U\subseteq D\
       \bigl(U\ne\varnothing\ \longrightarrow\
            \exists u\in U\ \forall v\in U\ \neg uEv\bigr).
\]
The witness must belong to $U$. Fullness makes this test actual
well-foundedness. Collapse by
assigning to each vertex the set of the values of its successors.
Induction on rank and extensionality give injectivity. Conversely,
the transitive closure of a hereditarily countable set together
with that set as root gives such a code. Equality of values is
rooted isomorphism, and membership is isomorphism to the subgraph
generated by some immediate successor of the other root. All maps
needed to test this are coded by sets of pairs of numbers. This is a
definable quotient. It contains every countable ordinal, whereas the
well-founded part of the closed graph itself consists only of $\HH$.
\end{proof}

\Needspace{10\baselineskip}
\subsection{Allowing an extra sort of rows}

Let $u$ have $K(u)=Z$. Start with the closed graph and vary only
the row of $u$, preserving compatibility. Let $\mathcal D$ consist
of all these possible rows, with incidence between $Z$ and $\mathcal D$.

\begin{proposition}\label{p:third}
The two-sorted structure $(Z,\in_*,\mathcal D,\in)$ is effectively
bi-interpretable without parameters with full three-sorted arithmetic
$(\omega,\RR,\PP(\RR),+,\cdot,\in_1,\in_2)$. The admissible finite
deletions from the row $Z$ are dense in $\mathcal D$ for pointwise
agreement but do not suffice by themselves to interpret the third sort.
\end{proposition}
\begin{proof}
By Lemma~\ref{l:closed} the new row must be dense in $Z$, so
\[
         \mathcal D=\{D:\HH\subseteq D\subseteq Z\}.
\]
Indeed $\HH$ consists of the isolated points and is dense. Finite
deletions outside $\HH$ realize every permissible finite pattern,
so their closure in $2^Z$ is exactly $\mathcal D$. There are only
continuum many such deletions, and even finite tuples from the two
sorts cannot supply a quotient of size $2^{|\RR|}$.

Use the arithmetic interpretation of Theorem~\ref{t:bi} with the
codes $x_a$ of \eqref{e:trace}. Put $Q=\{x_a:a\in\RR\}$. It is
definable and disjoint from $\HH$, since its members have infinite
rows. A family $F\subseteq\RR$ is represented by the unique variation
\[
                 (Z\setminus Q)\cup\{x_a:a\in F\}.
\]
In the reverse direction represent $Z$ by its valid history codes,
and a variation by any family of valid codes containing all the
codes of $\HH$, a condition expressible by \eqref{e:finite}.

Explicitly the two composite maps on the extra sorts are
\[
\begin{aligned}
 D &\longmapsto (Z\setminus Q)\cup\{x_{\code(z)}:z\in D\},\\
 F &\longmapsto \{\code(z):z\in (Z\setminus Q)\cup\{x_a:a\in F\}\}.
\end{aligned}
\]
The first is defined using $\Gamma$ of \eqref{e:graphcomp} and
incidence with $D$, the second using \eqref{e:arithcomp} on the
designated codes. Both preserve incidence under the corresponding
maps on the preceding sorts. Fullness gives existence and
extensionality gives uniqueness, extending the isomorphisms in
Theorem~\ref{t:bi}.
\end{proof}

\section*{Use of generative AI}
OpenAI's ChatGPT assisted in developing and checking mathematical
arguments, comparing the literature, and drafting and revising the text.

\end{document}